\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={The existence problem for von Neumann--Morgenstern stable sets in finite TU games},
  pdfauthor={Ruixue Yuan and Zhenyu Sun}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\Sig}{\Sigma^1_1}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\C}{\mathcal{C}}
\newcommand{\Src}{\mathsf{I}}
\newcommand{\rr}{\mathrel{\longrightarrow}}
\newcommand{\STAB}{\mathsf{STAB}}
\newcommand{\halt}{\mathrm{halt}}

\title{The existence problem for von Neumann--Morgenstern stable sets in finite TU games}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Given the full rational characteristic function of a finite game with transferable utility, does the game admit a von Neumann--Morgenstern stable set? We prove that this problem is lightface~$\Sig$-complete under computable many-one reductions. The result holds for every sufficiently large fixed number of players, even for superadditive games with nonnegative integral worths, zero singleton values and nonempty core.

For the upper bound we characterize existence by an infinite branch through a computable tree of finite linear feasibility tests. For the lower bound we construct a game whose dominance relation, after the core and the imputations it dominates have been removed, encodes a register program with unbounded choices. A stable set exists exactly when the program has an infinite run. The construction also gives a game with stable sets but no semialgebraic stable set. For constant-sum games the same complexity arises when a designated player must receive zero throughout the stable set, even on a family admitting explicit unrestricted solutions.
\end{abstract}

\tableofcontents

\section{Introduction}\label{intro}

A von Neumann--Morgenstern stable set~\cite{vNM} is a collection of imputations such that no member dominates another and every imputation outside the collection is dominated by a member. Lucas~\cite{Lucas} constructed a ten-person game with no stable set. This raises a decision problem. Given the worth of every coalition, can one determine whether a stable set exists?

Deng and Papadimitriou~\cite[pp.~258, 263--264]{DP} discussed this question for games specified by weighted graphs. They distinguished the decision problem for games from the undecidability of a class of logical sentences in which one can express existence. Here the input is a full table of rational worths. The reduction below constructs such a table and uses its coalition inequalities to encode an infinite computation. It imposes no graph representation on the table.

\paragraph{Dominance and stability.}
Let~$N$ be a finite nonempty set of players and let~$v:2^N\to\Q$ be the characteristic function of a transferable-utility (TU) game. We take~$v(\varnothing)=0$. For~$x\in\R^N$ write~$x(S)=\sum_{i\in S}x_i$. The imputation set is
\begin{equation*}
 I=\{x\in\R^N:x(N)=v(N),\ x_i\ge v(\{i\})\text{ for all }i\in N\}\,.
\end{equation*}
For~$x,y\in I$, write~$x\succ y$ if some nonempty coalition~$S$ satisfies
\begin{equation*}
 x(S)\le v(S)\qquad\text{and}\qquad x_i>y_i\quad(i\in S)\,.
\end{equation*}
We say that~$S$ can afford~$x$ when the first inequality holds. For any relation~$\succ$ on a set~$X$, put~$\Dom(K)=\{y\in X:\exists x\in K,\ x\succ y\}$. A set~$K\subseteq X$ is stable if
\begin{equation}\label{stability}
 K=X\setminus\Dom(K)\,.
\end{equation}
We use this orientation for all auxiliary relations and call~$x$ an attacker of~$y$ when~$x\succ y$. Internal stability means~$K\cap\Dom(K)=\varnothing$, and external stability means~$X\setminus K\subseteq\Dom(K)$.

The core is~$\C=\{x\in I:x(S)\ge v(S)\text{ for all }S\subseteq N\}$. Every core point is undominated and thus belongs to every stable set. A game is zero-normalized if every singleton has worth zero, and superadditive if~$v(S\cup T)\ge v(S)+v(T)$ for disjoint~$S,T$.

\paragraph{The decision problem.}
Let~$\N=\{0,1,2,\ldots\}$. Using any standard effective coding of rational tables by natural numbers, let~$\STAB$ be the set of codes of games admitting a stable set. A set~$A\subseteq\N$ is lightface analytic, or~$\Sig$, if membership of~$e$ can be expressed as~$\exists f\in\N^\N\,\theta(e,f)$ with~$\theta$ arithmetical. Completeness means membership in this class and hardness under computable many-one reductions. In particular, a~$\Sig$-complete set is undecidable.

\begin{theorem}\label{main}
The set~$\STAB$ is~$\Sig$-complete. There is an integer~$n_0$ such that for every fixed~$n\ge n_0$ the problem remains~$\Sig$-complete on superadditive, zero-normalized games with~$n$ players, nonnegative integral worths and nonempty core.
\end{theorem}

\paragraph{Proof strategy.}
For the upper bound, compactness lets us replace an unknown stable set by finite sets of witnesses at successively finer scales. The witnesses need not be nested. A branch records only the margins in the stability tests, and a Hausdorff limit recovers a stable set (Section~\ref{upper}).

For hardness, we first realize finite lists of strict affine comparisons by coalitions. Each comparison must hold at the same time as a weak budget inequality. A positive payment leaves the sum of four auxiliary coordinates strictly below a threshold but allows it to approach that threshold. Increasing a coordinate within this region can only enlarge the set of selected parameters (Sections~\ref{clock} and~\ref{realization}).

We then encode a register program by comparisons between points and open balls. At a choice instruction, a directed triangle forces each selected configuration with all register coordinates positive to have a legal coded successor. Conversely, taking closures of configurations along an infinite run produces a stable set (Sections~\ref{machine} and~\ref{equiv}). Section~\ref{fixed} shows how to vary the input without adding players and derives the obstruction to semialgebraic solutions. Sections~\ref{cs} and~\ref{counts} treat a prescribed payment in constant-sum games and a sharp player bound under a restriction on the witnessing coalitions.

\section{A computable tree of finite tests}\label{upper}

The two stability conditions require different approximations. A dominating imputation may spend the entire worth of the coalition, so a limit of unaffordable proposals can become affordable. For internal stability we therefore keep a positive margin in the budget whenever all gains are appreciable. For external stability we keep the budget exact and require a positive margin in the gains.

\begin{prop}\label{tree}
From a rational game one can compute a tree on the positive integers that has an infinite branch if and only if the game has a stable set.
\end{prop}
\begin{proof}
If~$I$ is empty, the empty set is stable and we return the full tree. Otherwise~$I$ is compact. Choose a computable dense sequence~$(q_j)_{j\ge1}$ in~$I$ by enumerating rational convex combinations of its vertices, allowing repetitions. Every stable set~$K$ is nonempty and compact. Indeed, for each fixed source and affordable coalition the strict gain conditions define a relatively open set of targets. Thus~$\Dom(K)$ is relatively open in~$I$.

For a node~$(f_1,\ldots,f_t)$ of positive length set~$\delta_k=1/f_k$. Accept the node if some nonempty set~$F\subseteq I$ of at most~$t^2$ points passes both tests below for each~$1\le k\le t$. First, for all~$x,z\in F$ and all nonempty coalitions~$S$, require
\begin{equation*}\label{int}\tag{I}
 x(S)\ge v(S)+\delta_k
 \qquad\text{or}\qquad \min_{i\in S}(x_i-z_i)\le 1/k\,.
\end{equation*}
Second, for each~$1\le j\le t$ require some~$x\in F$ such that
\begin{equation*}\label{ext}\tag{E}
 \norm{x-q_j}\le 1/k
 \quad\text{or}\quad
 \begin{cases}
 x(S)\le v(S),\\
 x_i-q_{j,i}\ge\delta_k\quad(i\in S)
 \end{cases}
 \quad\text{for some nonempty }S\,.
\end{equation*}
Both inequalities in the second alternative use the same coalition. Allowing repetitions, we can specify~$F$ by~$t^2$ vectors. Expanding the finite alternatives reduces acceptance to finitely many rational linear feasibility problems. For a prefix of length~$s>0$ retain one witness to~\eqref{ext} for each~$j,k\le s$. This preserves~\eqref{int} and leaves at most~$s^2$ points. We accept the empty node unconditionally.

Suppose first that~$K$ is stable. Fix~$k$. For each nonempty~$S$, the pairs~$(x,z)\in K^2$ with every gain on~$S$ at least~$1/k$ form a compact set. If it is nonempty, internal stability gives a strictly positive minimum of~$x(S)-v(S)$ there. External stability gives a second uniform bound on the compact set of targets at distance at least~$1/k$ from~$K$ in the sup norm. Each such target has a dominator in~$K$ whose minimum gain on a witnessing coalition remains at least half its original value in a neighborhood of the target. Take a finite subcover. Choose~$f_k$ so that~$\delta_k$ is below all the resulting positive bounds, ignoring empty sets. For any~$t$, choosing witnesses in~$K$ for~\eqref{ext} gives a set satisfying both tests. The sequence~$(f_k)$ is a branch.

Conversely, take a witnessing set~$F_t$ at each positive length along a branch. The nonempty compact subsets of~$I$ form a compact space in the Hausdorff metric. Pass to a subsequence converging to~$K$. For each fixed~$k$, approximate any pair in~$K^2$ by pairs from the same~$F_t$. The disjunction in~\eqref{int} is closed, so it holds on~$K^2$. A domination within~$K$ would violate~\eqref{int} as soon as~$1/k$ fell below the minimum gain.

For each fixed~$(j,k)$ take a convergent subsequence of the witnesses to~\eqref{ext}, keeping the alternative and, where applicable, the coalition fixed. Its limit belongs to~$K$ and satisfies the same test. For fixed~$k$ the set of targets for which~\eqref{ext} has a witness in~$K$ is closed, being the projection of a closed subset of~$I\times K$. It contains every~$q_j$, hence all of~$I$. For~$y\notin K$ take~$1/k<d_\infty(y,K)$. Only the domination alternative remains.
\end{proof}

An infinite branch is a function whose every finite prefix passes a computable test. This proves~$\STAB\in\Sig$.

\section{Affine comparisons and four clock coordinates}\label{clock}

For the lower bound we first describe a class of relations that can be realized by coalitions. Let~$Z$ be the disjoint union of finitely many nonempty compact rational polytopes~$D_i$, indexed by types~$1\le i\le m$, with~$m\ge2$. We include the type in the identity of each point. A relation~$R$ on~$Z$ is given by finitely many clauses. A clause from type~$j$ to a \emph{distinct} type~$i$ specifies a conjunction
\begin{equation}\label{comparisons}
 L_\ell(z)>M_\ell(y)\qquad (1\le\ell\le h),\qquad z\in D_j,\quad y\in D_i\,,
\end{equation}
where the forms are rational affine. We write~$zRy$ if at least one clause holds. We allow constant forms and the empty conjunction. Any strict affine inequality in~$(z,y)$ can be put in the form~\eqref{comparisons}.

The game will give each point four further coordinates, called clocks, and a scalar~$t$ that contributes to the cost of a proposal. Set
\begin{equation*}
 B=\tfrac12,\qquad |c|=\sum_{k=1}^4 c_k,\qquad
 U=\{c\in[0,1]^4:|c|<B\}\,.
\end{equation*}
Write~$d\gg c$ if every coordinate of~$d$ strictly exceeds the corresponding coordinate of~$c$. For a positive rational~$\eta$, define the relation on~$Z\times U\times[0,1]$ by
\begin{equation}\label{clockedge}
 (z,d,t)\succ(y,c,t')
 \quad\Longleftrightarrow\quad
 zRy,\quad d\gg c,\quad t>0,\quad |d|+\eta t\le B\,.
\end{equation}
The condition~$t>0$ rules out a source on the boundary~$|d|=B$, while every~$d\in U$ allows some positive~$t$. The value of~$t'$ plays no role.

\begin{lemma}[Persistence]\label{persist}
A stable set for~\eqref{clockedge} contains~$(y,c,t')$ exactly when~$y\in W_c$, independently of~$t'$, for a family~$(W_c)_{c\in U}$ satisfying
\begin{equation}\label{rec}
 y\in W_c\quad\Longleftrightarrow\quad
 \text{there are no }d\in U,\ z\in W_d\text{ with }d\gg c\text{ and }zRy\,.
\end{equation}
Conversely, every such family gives a stable set. We have~$W_c\subseteq W_d$ whenever~$c\le d$ coordinatewise, and each~$W_c$ is internally stable for~$R$. If~$W$ is stable for~$R$, the constant family~$W_c=W$ satisfies~\eqref{rec}.
\end{lemma}
\begin{proof}
All points with a common~$(y,c)$ have the same incoming neighbors. Equation~\eqref{stability} gives them the same membership. At every~$d\in U$ we can choose~$t\in(0,1]$ with~$|d|+\eta t\le B$. Thus the stable set equation reduces exactly to~\eqref{rec}. Increasing~$c$ can only reduce the set of potential attackers, giving the inclusion. If~$z,y\in W_c$ and~$zRy$, choose~$d\gg c$ still in~$U$. Then~$z\in W_d$, contradicting~\eqref{rec} for~$y$. The same availability of a strictly larger clock vector proves the assertion about constant families.
\end{proof}

The sets~$W_c$ need not be assumed externally stable for~$R$. The following observation lets us force the presence of an attacker even when the family varies with~$c$.

\begin{lemma}[Three copies]\label{cycle}
Let three types be copies of a common parameter space with a common subset of eligible parameters. Among the three types take exactly the edges from every eligible point in one copy to every eligible point in the next, in cyclic order. Suppose~\eqref{rec} holds. For every~$c_0\in U$ and every eligible~$y$, some~$W_c$ with~$c\ge c_0$ contains a point outside the three types that attacks a copy of~$y$ under~$R$.
\end{lemma}
\begin{proof}
Call a copy occupied at~$c$ if it contains an eligible point of~$W_c$. Among~$c\ge c_0$ in~$U$, choose one maximizing the number of occupied copies. This maximum exists because the count takes only finitely many values. By persistence exactly the same copies are occupied at every~$d\gg c$ in~$U$. At most one is occupied by internal stability. Consequently there is an unoccupied copy with unoccupied predecessor. Its point with parameter~$y$ is absent at~$c$. By~\eqref{rec} it has an attacker in some~$W_d$ with~$d\gg c$, and that attacker must come from outside the three types.
\end{proof}

\section{Realization by a rational game}\label{realization}

The construction separates two tasks. First we use domination by core imputations to restrict the possible payments to a polytope. We then assign one coalition to each clause. After removing the core and the points it dominates, every edge left in the game will come from one of these coalitions.

\subsection{Imposing a polytope by coalitions}

Represent a coordinate~$z_k\in[0,b_k]$, with rational~$b_k>0$, by a pair of players paid~$(z_k,b_k-z_k)$. Give the pair worth~$b_k$. We may use several pairs for the same coordinate. A representation is \emph{consistent} with a polytope~$P$ if every pair receives its budget, copies agree and the resulting vector belongs to~$P$. We refer to the first player by the name of the coordinate and to the second by its complement.

\begin{lemma}\label{poly}
Let~$P\subseteq\prod_k[0,b_k]$ be a nonempty rational polytope whose projection onto each coordinate is the full interval. One can effectively choose finitely many copies and coalitions within this block so that every consistent representation pays each listed coalition at least its worth. For any nonnegative payment vector with an underpaid pair, or with all pair totals correct but inconsistent representation, some consistent representation strictly improves all members of a listed coalition while paying it exactly its worth. All worths are nonnegative and singleton worths are zero.
\end{lemma}
\begin{proof}
If a pair is underpaid, split the shortfall positively between its members. Full projection extends the resulting split to a point of~$P$. For each ordered pair of distinct copies of coordinate~$k$, give worth~$b_k$ to the coalition consisting of the first player of one copy and the second of the other. With correct pair totals, if the first payments differ, take the first player from the lower copy and the second from the higher one. Any common first payment strictly between the two values improves both players, and again extends to~$P$.

It remains to treat an aligned vector~$y$ in the box but outside~$P$. For each nonempty face~$F$, including~$P$ itself, form the cone of inward normals
\begin{equation*}
 C_F=\{a:a\cdot p=\min_{z\in P}a\cdot z\ \text{for all }p\in F\}\,.
\end{equation*}
For each sign pattern of a nonzero vector in~$C_F$, including the positions of its zero entries, choose one integral vector~$a$ in the cone with that pattern. These choices are effective. The cone has a rational description from the vertices of~$P$ and~$F$. By homogeneity we can require every prescribed positive entry to be at least~$1$ and every negative entry at most~$-1$. Rational feasibility followed by clearing denominators gives the desired vector.

For each such~$a$, take~$a_k$ first players if~$a_k>0$ and~$-a_k$ second players if~$a_k<0$. Use enough copies for all these choices. Give this coalition worth
\begin{equation*}
 \sum_{a_k<0}|a_k|b_k+\min_{z\in P}a\cdot z\,.
\end{equation*}
This is its minimum payment on~$P$. It is nonnegative, and full projection makes it zero for a singleton. All previous worths are also minima on~$P$, so repeated listings agree.

Take a Euclidean nearest point~$p\in P$ to~$y$. The projection inequality~$(p-y)\cdot(z-p)\ge0$ holds for all~$z\in P$. The minimizing face for~$p-y$ therefore contains~$p$, hence contains its minimal face~$F$. Thus~$p-y\in C_F$, even if~$P$ has smaller dimension than the box. Our integral representative with the same signs is still minimized at~$p$. Its coalition is paid exactly its worth there. Each chosen first player gains~$p_k-y_k>0$ and each chosen second player gains~$y_k-p_k>0$.
\end{proof}

\subsection{Pure types and the core}

Use four unit pairs without copies for the clocks~$c=(p,q,r,s)$. Denote the two sums by~$\alpha=p+q$ and~$\beta=r+s$. All other pairs will represent a single polytope~$P$. We construct~$P$ from the join of the polytopes~$D_i\times[0,1]$ and two apices denoted by~$+$ and~$-$. Its variables satisfy
\begin{equation}\label{join}
 \begin{gathered}
 a,b,\mu_1,\ldots,\mu_m\ge0,\qquad a+b+\sum_i\mu_i=1\,,\\
 u_i\in\mu_i D_i,\qquad 0\le\tau_i\le\mu_i\qquad(1\le i\le m)\,.
 \end{gathered}
\end{equation}
Here~$a,b$ are the weights of~$+,-$, respectively. If~$\mu_i=1$, we call the point \emph{pure of type~$i$} and write its parameters as~$(u_i,t)$ with~$t=\tau_i$. For~$\mu_i=0$ we have~$u_i=0$. Indeed, multiplying the right sides of a system of inequalities for~$D_i$ by~$\mu_i$ gives precisely the required description, since~$D_i$ is bounded.

Payment coordinates on this join are affine functions. To prescribe a function with restriction~$\lambda_i\cdot z+\gamma_i t+\rho_i$ on each pure type and values~$h_+,h_-$ at the apices, take
\begin{equation*}
 a h_+ + b h_- + \sum_i(\lambda_i\cdot u_i+\gamma_i\tau_i+\rho_i\mu_i)\,.
\end{equation*}
Include~$a,b$ and the coordinates
\begin{equation*}
 f_i=a+\mu_i,\qquad g_i=a+\sum_{j\ne i}\mu_j,\qquad a+\tau_i\,.
\end{equation*}
All have range~$[0,1]$, and~$f_i+g_i=1+a-b$. To recover~$u_i$, include for each nonconstant component its affine rescaling to~$[0,1]$ on type~$i$, with value zero on the other types and values~$1,0$ at~$+,-$. Constant components of~$u_i$ are fixed multiples of~$\mu_i$. These coordinates determine the join point uniquely. We will add further affine coordinates for the clauses below. Let~$P$ be the image under the complete list of payment coordinates.

Apply Lemma~\ref{poly} to~$P$ only after all coordinates have been included. Take the grand worth to be the sum of all pair budgets, counting the clocks and every copy. A consistent imputation represents a point of~$P$ and pays each clock pair its budget. Whenever a coordinate has several copies, fix one for use in the following coalitions.

In addition to the pair and polytope coalitions, introduce coalitions of worth~$2$ with payment sums
\begin{equation}\label{guards}
 p+q+(1-a)+b,\qquad r+s+(1-b)+a,\qquad
 r+s+f_i+g_i\quad(1\le i\le m)\,.
\end{equation}
Each summand represents a different player. We call these coalitions \emph{guards}. On consistent imputations their core inequalities reduce to
\begin{equation}\label{core}
 \alpha\ge 1+a-b,\qquad \beta\ge 1-a+b\,.
\end{equation}

The core~$\C$ consists exactly of the consistent imputations satisfying~\eqref{core}. To see this, first note that such points have~$|c|\ge2$. All clause coalitions introduced below contain the four clock players and have worth less than~$1$. Unlisted proper coalitions have worth zero. Hence all the core inequalities hold. Every point of~$P$ extends to such an imputation by setting all clocks to~$1$. Each clock separately has full projection, since we can take~$a=b=0$ and set the other three clocks to~$1$.

If the pair totals are incorrect, at least one pair is underpaid by efficiency. Full projection allows a core point to improve both its members. If the pair totals are correct but the representation is inconsistent, Lemma~\ref{poly} gives a dominator that extends to a core point. Thus every inconsistent imputation belongs to~$\Dom(\C)$. A consistent imputation violating~\eqref{core} fails a guard inequality, which proves the description of~$\C$.

\begin{lemma}\label{guard}
If a consistent imputation dominates another consistent imputation via a guard, the target belongs to~$\Dom(\C)$. Among consistent imputations with~$|c|<1$, exactly the pure points lie outside~$\Dom(\C)$.
\end{lemma}
\begin{proof}
Keep the source's point of~$P$ fixed. Affordability says that the two clocks in the guard sum to at most the corresponding threshold in~\eqref{core}. Increase them weakly to reach that threshold, which lies in~$[0,2]$, and set the two unused clocks to~$1$. The new source belongs to~$\C$ and retains all strict gains.

Now fix a target with~$|c|<1$. Each of~$p,q,r,s$ is below~$1$. For either~$(p,q)$ or~$(r,s)$, we can increase both entries strictly to reach any larger total at most~$2$, distributing the increment in proportion to the two gaps from~$1$.

Suppose~$a>0$ and~$\alpha<1+a-b$. Move a small mass~$\delta>0$ from~$a$ to~$b$. Both~$1-a$ and~$b$ increase. Choose~$\delta$ small enough that~$1+a-b-2\delta>\alpha$, increase~$p,q$ strictly to this new sum and set~$r=s=1$. This gives core domination via the first guard. If~$b>0$ and~$\beta<1-a+b$, interchange the apices and the two sums. Whenever~$a+b>0$, one of these operations applies. If only one weight is positive, its threshold exceeds~$1$. If both are positive, the thresholds sum to~$2$.

Suppose next that~$a=b=0$ and~$0<\mu_i<1$. Increase~$a$ to~$\delta$ by taking~$\delta/2$ from~$\mu_i$ and~$\delta/2$ from the remaining types in proportion to their weights. Keep the parameters within each type fixed. Both~$f_i$ and~$g_i$ rise by~$\delta/2$. For sufficiently small~$\delta$, increase~$r,s$ strictly to sum to~$1-\delta$ and set~$p=q=1$. This gives core domination via the third guard.

At a pure point~$1-a=1-b=1$, and for each~$i$ at least one of~$f_i,g_i$ equals~$1$. A consistent source cannot strictly improve every member of any guard. Pair and polytope coalitions cannot dominate a consistent target, and a core source cannot afford any clause coalition.
\end{proof}

\subsection{A coalition for each clause}

For each clause~\eqref{comparisons} from~$j$ to~$i$ introduce separate payment coordinates. On pure types the first two coordinates are~$\one_j$ and~$1-\one_i$, where~$\one_k$ is the indicator of type~$k$. A strict increase in both coordinates forces the source to be of type~$j$ and the target of type~$i$.

For comparison~$\ell$, apply the same rational affine map of positive slope to~$L_\ell$ and~$M_\ell$. Use the resulting functions as the restrictions of one coordinate to~$j$ and~$i$, respectively. Choose the map to place both ranges in~$[0,1]$, and use zero on all other types. Give the two indicators and these comparison coordinates values~$1,0$ at~$+,-$. Write~$F$ for their sum before scaling, and set~$D=h+3$ for a clause with~$h$ comparisons.

The next coordinate balances the cost of the comparisons. Give it value~$D-F$ on type~$j$, zero on other pure types and values~$D,0$ at the apices. On type~$j$ it is at least~$1$. The last coordinate equals~$t$ on type~$j$, zero on all other pure types and~$1,0$ at the apices. Scale all the new coordinates of every clause by the same rational~$\eta>0$, chosen so that~$B+\eta D<1$ for every clause. The apices realize both endpoints of each scaled interval, as required by Lemma~\ref{poly}.

Use the first players of these scaled coordinates together with the four clock players as the clause coalition. Its worth is
\begin{equation}\label{budget}
 B+\eta D\,.
\end{equation}
The clause coalitions are distinct because each has its own players. They use all four clocks, whereas the guards use two and the coalitions of Lemma~\ref{poly} use none. Together with the clock pairs and the grand coalition this completes the table.

\begin{theorem}[Realization]\label{real}
The resulting rational game has a stable set if and only if~\eqref{clockedge} has a stable set. Its core contains two opposite corners of the box of pair payments.
\end{theorem}
\begin{proof}
Let~$Y=I\setminus(\C\cup\Dom(\C))$. Since every core point is undominated and belongs to every stable set, restriction to~$Y$ and adjoining~$\C$ are inverse operations on stable sets. In fact the core dominates all points removed except its own members, and there are no edges in either direction between~$\C$ and~$Y$.

By Lemma~\ref{guard}, any edge within~$Y$ must use a clause coalition. The source has clock sum less than~$1$ by~\eqref{budget}. The target has even smaller clock sum. Both are therefore pure. The two indicators force the ordered pair of types~$(j,i)$, and the comparison coordinates impose exactly~\eqref{comparisons}. The balancing coordinate increases strictly, and the last coordinate does so exactly when~$t>0$. With source clock vector~$d$, affordability becomes
\begin{equation*}
 |d|+\eta(D+t)\le B+\eta D
 \quad\Longleftrightarrow\quad |d|+\eta t\le B\,.
\end{equation*}
In particular~$|d|<B$. Every pure point with clocks in~$U$ belongs to~$Y$ by~\eqref{core} and Lemma~\ref{guard}. Denote the embedding of~$Z\times U\times[0,1]$ by~$\iota$ and its image by~$X$. The calculation proves in both directions that the induced relation on~$X$ is~\eqref{clockedge}. Every point of~$Y\setminus X$ is isolated within~$Y$, including all remaining points with clock sum~$B$. Consequently the stable sets of the game are exactly
\begin{equation*}
 \C\ \cup\ (Y\setminus X)\ \cup\ \iota(K)\,,
 \qquad K\ \text{stable for~\eqref{clockedge}}\,.
\end{equation*}

At the~$+$ apex take~$(p,q,r,s)=(1,1,0,0)$, and at the~$-$ apex take~$(0,0,1,1)$. Both satisfy~\eqref{core}. Every coordinate takes opposite endpoints at these two points, including all copies.
\end{proof}

\begin{lemma}[Superadditive closure]\label{closure}
For a nonnegative zero-normalized game with nonempty core, define
\begin{equation*}
 \widehat v(S)=\max_{\pi}\sum_{T\in\pi}v(T)\,,
\end{equation*}
where~$\pi$ ranges over partitions of~$S$, with the empty sum for~$S=\varnothing$. Then~$\widehat v$ is superadditive and preserves the imputation set, the core and the entire dominance relation.
\end{lemma}
\begin{proof}
Combining partitions of disjoint coalitions proves superadditivity. Each core point pays every coalition at least every partition sum on it. In particular~$\widehat v(N)=v(N)$. The singleton values are unchanged, and~$\widehat v\ge v$, so both the imputation set and the core are unchanged. If~$x(S)\le\widehat v(S)$ for nonempty~$S$, some block~$T$ of a maximizing partition satisfies~$x(T)\le v(T)$. Strict gains on~$S$ imply strict gains on~$T$. The converse follows from~$\widehat v\ge v$. This is the partition argument used by Lucas~\cite[Section~8]{Lucas}.
\end{proof}

\section{Encoding a register program}\label{machine}

A finite program has~$d\ge1$ registers with values in~$\N$, an initial state~$q_0$ and a halt state. A deterministic instruction increments one register, jumps, or branches on whether a register is zero, decrementing it in the positive case. A choice instruction overwrites one register with an arbitrary natural number in a single step and jumps to a prescribed state. Every nonhalting configuration has a successor.

\begin{lemma}\label{source}
There is a fixed program for which the set of inputs~$e$ admitting an infinite run from registers~$(e,0,\ldots,0)$ is~$\Sig$-complete.
\end{lemma}
\begin{proof}
Use the~$\Sig$-complete set of indices of primitive recursive trees on~$\N$ with an infinite branch~\cite[Theorem~4.6(g)]{CMR}. Concretely, enumerate primitive recursive predicates~$P_e$ on finite sequences by their syntax, assigning the constantly false predicate to invalid codes. Put~$\sigma\in T_e$ if~$P_e$ holds on every prefix of~$\sigma$, including the empty sequence and~$\sigma$ itself. This presentation gives trees uniformly, and a primitive recursive test for a tree can be used unchanged as~$P_e$.

The program keeps~$e$ and a code for the current sequence. It tests the empty sequence, then repeatedly chooses a number, appends it and tests the new sequence for membership in~$T_e$. A failed test leads to the halt state. Evaluation of a syntactically given primitive recursive predicate is total computable, so each deterministic stage terminates. These operations can be implemented by a fixed finite register program. For instance, store the two stacks of a Turing machine as integers in a fixed base with nonzero digits. Push uses multiplication by the base and addition of a digit. Pop uses quotient and remainder by the base. Loops of unit transfers with scratch registers perform both operations.

Every infinite run makes infinitely many choices, and their successive prefixes form a branch. Conversely a branch supplies all the choices for an infinite run. Existence of such a sequence of choices is itself a~$\Sig$ condition.
\end{proof}

Encode a register value~$n$ by~$2^{-n}$ and write
\begin{equation*}
 D_+=\{2^{-n}:n\in\N\},\qquad D_* =D_+\cup\{0\}\,.
\end{equation*}
For initial register values~$(n_1,\ldots,n_d)$ put~$x^0=(2^{-n_1},\ldots,2^{-n_d})$. The set~$D_*$ is closed and all its positive points are isolated. We construct~$R$ so that its selected configurations can include limits with zero coordinates, but a run extracted from the initial configuration always has positive coordinates.

\paragraph{Configurations and balls.}
In a unit cube let~$B(u,r)$ be the intersection of the cube with the open sup-norm ball of center~$u$ and radius~$r$. The center ranges over the cube and~$0\le r\le1$. In particular~$B(u,0)=\varnothing$. For each state~$q$ use one type~$A_q(x)$ for points of~$[0,1]^d$ and a second type~$H_q(u,r)$ for balls. Write~$\rr$ for the edges of~$R$. Include both edges
\begin{equation}\label{balls}
 A_q(x)\rr H_q(u,r),\qquad H_q(u,r)\rr A_q(x)
 \qquad\text{if }\norm{x-u}<r\,.
\end{equation}
A singleton type~$\Src$ has no incoming edges. It attacks~$H_{q_0}(u,r)$ exactly when~$\norm{x^0-u}<r$.

For each deterministic branch from~$q$ to~$q'$ with domain~$O$ and affine update~$F$, include
\begin{equation}\label{step}
 A_q(x)\rr H_{q'}(u,r)
 \qquad\text{if }x\in O\text{ and }\norm{F(x)-u}<r\,.
\end{equation}
An increment replaces~$x_k$ by~$x_k/2$. A zero branch uses~$x_k>3/4$ and the identity update. A positive branch uses~$x_k<3/4$ and replaces~$x_k$ by~$2x_k$. Other registers are unchanged. A jump uses the identity, and jumps and increments have the full cube as domain. The domains are relatively open and the updates agree with the program on~$D_+^d$. Formula~\eqref{step} is the defining inequality even when~$x$ is not a code and~$F(x)$ lies outside the cube. There is no such update for a choice instruction.

\paragraph{Checking register values.}
Add one pair of types~$A_*(z),H_*(u,r)$ on the one-dimensional cube, with both edges in~\eqref{balls}. For each state~$q$ and register~$k$, add the projection edges in the first line below. The second line implements doubling of a verifier value.
\begin{align*}
 A_q(x)&\rr H_*(u,r) &&\text{if }|x_k-u|<r\,,\\
 A_*(z)&\rr H_*(u,r) &&\text{if }z<3/4\text{ and }|2z-u|<r\,.
\end{align*}
A singleton~$E$ receives edges from all~$A_{\halt}(x)$ and from all~$A_*(z)$ with~$1/2<z<1$. Its only outgoing edges go to each of three further singleton types. These form a directed triangle and have no other incident edges. The triangle will force~$E$ to be present, thereby excluding both halting and invalid positive codes.

\paragraph{An arbitrary natural number in one step.}
For each instruction that overwrites register~$k$ at~$q$ and jumps to~$q'$, introduce three copies of~$[0,1]^d\times[0,1]$. Write~$(z,r)$ for a point in any copy. Declare it eligible if
\begin{equation}\label{eligible}
 0<r<\min_\ell z_\ell\,.
\end{equation}
Join all eligible points in each copy to all eligible points in the next, cyclically. Each eligible target in each copy has two other possible kinds of incoming edges,
\begin{align}
 H_q(u,s)&\rr(z,r) &&\text{if }\norm{z-u}+r/2<s\,,\label{miss}\\
 A_{q'}(y)&\rr(z,r) &&\text{if }y\in(0,1]^d\text{ and }|y_\ell-z_\ell|<r\ (\ell\ne k)\,.\label{hit}
\end{align}
The first edge comes from a ball containing~$z$. The second tests a possible successor on all retained registers and requires positivity even in the overwritten register. The ineligible points are isolated. These copies have no other outgoing edges.

This completes the list. All tests expand into finite conjunctions of strict rational affine inequalities. Each edge joins distinct types, even for a jump from a state back to itself. Thus~$R$ has the form required in Section~\ref{clock}.

\section{Infinite runs and stable sets}\label{equiv}

\begin{prop}\label{run}
The program has an infinite run from its initial configuration if and only if the associated relation~\eqref{clockedge} has a stable set.
\end{prop}

\begin{proof}
\emph{From a stable set to a run.}
Take the family~$(W_c)$ of Lemma~\ref{persist}. Call a point of~$Z$ present if it occurs in at least one~$W_c$. Since~$\Src$ has no attackers, it belongs to every~$W_c$. Internal stability excludes all balls containing~$x^0$ in state~$q_0$ at every clock. These are the only potential attackers of~$A_{q_0}(x^0)$, so~\eqref{rec} puts that point in every~$W_c$.

Suppose~$A_q(x)\in W_c$ and~\eqref{step} applies with~$F(x)$ in the cube. For every~$d'\gg c$ in~$U$, persistence places~$A_q(x)$ in~$W_{d'}$. Internal stability there excludes each ball of state~$q'$ containing~$F(x)$. Equation~\eqref{rec} now gives~$A_{q'}(F(x))\in W_c$. The same argument puts every register value in the type~$A_*$ at~$c$ and propagates doubling in its specified domain whenever the image lies in the unit interval.

In fact~$E$ belongs to every~$W_c$. Otherwise~\eqref{rec} would give an attacker of~$E$ at some higher clock, and persistence would exclude~$E$ throughout the upper region above that clock. This contradicts Lemma~\ref{cycle} for the singleton triangle, whose only possible outside attacker is~$E$. Hence no halting configuration and no~$A_*(z)$ with~$1/2<z<1$ is present. Every positive coordinate of a present configuration belongs to~$D_+$. Indeed, starting from any other number in~$(0,1]$, repeated doubling first crosses~$1/2$ at a value strictly between~$1/2$ and~$1$. All earlier values lie below~$1/2$.

Consider a choice instruction and a point~$A_q(x)\in W_c$ with~$x\in D_+^d$. Take~$r=\frac13\min_\ell x_\ell$. Each interval~$(x_\ell-r,x_\ell+r)$ meets~$D_+$ only at~$x_\ell$, since any other code differs by at least~$x_\ell/2$. Apply Lemma~\ref{cycle} to the eligible parameter~$(x,r)$ above~$c$. A ball giving~\eqref{miss} would contain~$x$ and so is excluded at every clock above~$c$. The outside attacker must give~\eqref{hit}. It is a present~$A_{q'}(y)$ with~$y\in D_+^d$ and~$y_\ell=x_\ell$ for all~$\ell\ne k$. This is exactly a legal successor, including when there are no retained registers.

Starting from~$x^0$, each present coded configuration thus has a present coded successor and none is halting. At a choice step we may take the least natural number giving a present successor. This defines an infinite run without any computability assumption on the sets~$W_c$.

\medskip
\noindent\emph{From a run to a stable set.}
Fix an infinite run. Let~$K_q$ be the closure in the cube of the coded vectors occurring at~$q$, with~$K_q=\varnothing$ for an unvisited state. Then~$K_q\subseteq D_*^d$. Each all-positive member of~$K_q$ occurs on the run, since it is isolated in~$D_*^d$. For a deterministic branch we have
\begin{equation*}
 F(K_q\cap O)\subseteq K_{q'}\,.
\end{equation*}
Indeed, a sequence of run vectors converging to a point of~$K_q\cap O$ is eventually in~$O$. Their successors converge to the image under~$F$ by continuity. This accounts also for limit vectors with zero coordinates.

Construct~$W\subseteq Z$ by selecting~$\Src$ and~$E$, all~$A_q(x)$ with~$x\in K_q$, and all~$A_*(z)$ with~$z\in D_*$. Select a ball exactly when it misses the corresponding closed set~$K_q$ or~$D_*$. Select all ineligible choice tests, no eligible tests and none of the singleton triangle.

These selections are internally stable for~$R$. The initial point lies in~$K_{q_0}$, and the displayed inclusion prevents a transition into a selected ball. Register projections belong to~$D_*$, which is closed under doubling below~$3/4$. The halt state is unvisited and~$D_*$ misses~$(1/2,1)$, so neither kind of attacker of~$E$ was selected.

Every unselected ball contains a selected point. Every unselected configuration or verifier value lies in a ball disjoint from its closed set. These attacks use~\eqref{balls}, and~$E$ attacks the singleton triangle. For an eligible test~$(z,r)$, if~$B(z,3r/4)$ misses~$K_q$, the selected ball~$H_q(z,3r/4)$ gives~\eqref{miss}. Otherwise take a vector of~$K_q$ in that ball. All its coordinates are positive by~\eqref{eligible}, so it occurs on the run. Its successor gives~\eqref{hit}, since every retained coordinate is within~$3r/4$ of the corresponding coordinate of~$z$. This proves external stability. Lemma~\ref{persist} now yields the stable set~$W\times U\times[0,1]$ for~\eqref{clockedge}.
\end{proof}

\begin{remark}
For undecidability alone one may omit the choice instructions and their tests. Applied to a deterministic two-counter machine, the construction then gives a stable set exactly in the nonhalting case. The increment and conditional-decrement instructions suffice for undecidability of halting~\cite[Definition~2 and Theorem~6]{Dud}. The unbounded choices give the stronger analytic lower bound.
\end{remark}

\section{A fixed number of players}\label{fixed}

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{tree} gives the upper bound. Given an index~$e$, use the program of Lemma~\ref{source} with initial vector~$(2^{-e},1,\ldots,1)$. Proposition~\ref{run} and Theorem~\ref{real} turn existence of an infinite run into existence of a stable set for a rational game, with equivalence in both directions. All steps compute finite data, and Lemma~\ref{closure} makes the game superadditive. We must still bound the number of players independently of~$e$. Even with a fixed number of payment coordinates, varying facet normals in Lemma~\ref{poly} could require arbitrarily many copies.

\medskip
\noindent\emph{Keeping the coefficient matrix fixed.}
Fix all clause scales, including~$\eta$, independently of the input. The only varying number is~$h=2^{-e}$. It occurs in the comparisons for the edges from~$\Src$ to the initial balls, in the form~$\pm h>\pm u_1-r$ with matching signs. For each of these comparisons we can use the fixed rescaling~$s\mapsto(s+2)/3$, since all values lie in~$[-2,1]$. In the affine extensions from the pure types, the varying terms are multiples of~$h\mu_{\Src}$. This applies also to the balancing payment.

Adjoin a single variable~$w$ to~\eqref{join} and impose
\begin{equation}\label{fixednormal}
 0\le w\le\mu_{\Src},\qquad w\le h,\qquad w\ge h+\mu_{\Src}-1\,.
\end{equation}
Use~$w$ in place of~$h\mu_{\Src}$ at every occurrence, and include the payment~$a+w$ so that the enlarged representation remains injective. The choice~$w=h\mu_{\Src}$ always works. At pure~$\Src$ the constraints force~$w=h$, and at all other pure types and both apices they force~$w=0$. The added payment has range~$[0,1]$ with opposite values at the apices.

At a mixed point with~$\mu_{\Src}>0$, the modified payments agree with the original affine extensions evaluated with input~$w/\mu_{\Src}\in[0,1]$. Consequently all range bounds remain valid. When~$\mu_{\Src}=0$, the payments are independent of~$h$. The guards ignore~$w$, and any redistribution of masses in Lemma~\ref{guard} still admits an extension by~\eqref{fixednormal}. The proof of Theorem~\ref{real} therefore applies without changing the relation on pure points.

\medskip
\noindent\emph{Bounding the number of copies.}
The inequalities for the enlarged join and the equations defining all payment coordinates now have a fixed rational coefficient matrix. Only the right-hand side varies with~$e$. Fourier--Motzkin elimination preserves this property, since the multipliers used to cancel a variable depend only on its coefficients. Thus~$P$ has a description by a fixed list of row vectors with varying bounds.

Each inward normal cone is generated by rows active at a relative interior point of a face, writing the inequalities with sign~$\ge$ and including both signs of every equality. For each subset of the fixed row list, consider its nonnegative span and choose an integral representative of each realizable nonzero sign pattern as in Lemma~\ref{poly}. Let~$M$ be the maximum of~$1$ and the absolute values of all entries of all representatives. This finite computable number is independent of~$e$. Use~$M$ copies of each payment coordinate of~$P$ and impose the crossed pair constraints even on unused copies. Only the coalitions for actual faces are needed. The numbers of clock pairs, types and clause coordinates are fixed. This gives a single player count~$n_0$.

\medskip
\noindent\emph{Additional players and integral worths.}
Superadditive closure preserves the players and the core. For any~$n\ge n_0$ add~$n-n_0$ null players, setting~$v'(S)=\widehat v(S\cap N)$ for the original player set~$N$. The extended game is superadditive, and each old core point extended by zeros belongs to the new core. If an imputation pays the new players a positive total, some original pair is underpaid. The full projection of the old core onto that pair gives a core dominator extended by zeros. Hence all stable sets lie on the face where the new players receive zero. On this face dominance is unchanged, and every old stable set extended by zeros dominates all points off the face because it contains the extended old core.

Finally multiply all worths by a common positive denominator. Scaling the imputations by the same factor preserves all dominance comparisons and the core inequalities. This proves the claim for integral tables. The restrictions in the theorem are decidable from the table, using rational linear feasibility for the core.
\end{proof}

\begin{cor}\label{nonsemialg}
There is a rational superadditive game with nonempty core that admits stable sets but admits no semialgebraic stable set, even with arbitrary real parameters.
\end{cor}
\begin{proof}
Use a program with one register initially zero and a single active state~$q$ that increments the register and returns to~$q$ forever. The infinite run gives a stable set. Conversely, for any stable set the initial point and the deterministic updates force~$A_q(2^{-n})$ into every~$W_c$ for every~$n\in\N$. The verifier excludes all other positive values.

Fix~$c=0$ and~$t=0$. In the construction of Theorem~\ref{real} the map~$x\mapsto\iota(A_q(x),0,0)$ is affine on~$[0,1]$. The inverse image of the stable set under this map, intersected with~$(0,1]$, is exactly~$D_+$. A semialgebraic subset of the line is a finite union of intervals and points, as is seen by cutting the line at the finitely many roots of the nonzero polynomials in a defining formula. This rules out~$D_+$. Lemma~\ref{closure} preserves every stable set.
\end{proof}

\section{Constant-sum games and a prescribed zero payment}\label{cs}

A game is constant-sum if~$v(S)+v(N\setminus S)=v(N)$ for all~$S\subseteq N$. Subtracting the additive game~$S\mapsto\sum_{i\in S}v(\{i\})$ and translating payoffs by the same singleton values preserves superadditivity, constant sum and dominance. A prescribed payment must be translated as well. In particular, the constraint~$x_i=0$ becomes~$x'_i=-v(\{i\})$. We first consider zero-normalized superadditive games and write~$V=v(N)$. If~$V=0$, the only imputation is the zero vector. Assume~$V>0$.

\begin{lemma}\label{restrict}
If~$K\subseteq N$ has~$v(K)=V$, extension by zero gives a bijection between the stable sets of the restriction to~$K$ and the stable sets of the full game supported on the face~$x(K)=V$.
\end{lemma}
\begin{proof}
On the face, no player outside~$K$ can strictly gain in a comparison between two points. Dominance there is exactly dominance in the restricted game. For a target~$y$ with~$y(K)<V$, distribute~$V-y(K)$ strictly positively over~$K$, obtaining a restricted imputation~$z$ with~$z_i>y_i$ throughout~$K$. If~$z$ belongs to the restricted stable set, its zero extension dominates~$y$ via~$K$. Otherwise a selected point dominating~$z$ also dominates~$y$ via the same coalition.
\end{proof}

In a zero-normalized constant-sum game, deleting any one player leaves a coalition of full worth. By the classical existence theorem for four-person games~\cite[pp.~82--83]{Forgo}, also recalled in~\cite{MM}, Lemma~\ref{restrict} gives existence through five players in the superadditive constant-sum class. More generally, let~$n_*$ be the smallest size of a superadditive game without a stable set. An unsolvable superadditive constant-sum game must have at least~$n_*+1$ players, since every restriction obtained by deleting one player must be unsolvable. The inequality still holds if~$n_*$ is taken over all TU games.

\begin{theorem}\label{csconstraint}
Given a rational superadditive constant-sum game and a designated player, deciding whether some stable set pays that player zero at every imputation is~$\Sig$-complete. Hardness holds even for zero-normalized games for which an unrestricted stable set can be exhibited explicitly.
\end{theorem}
\begin{proof}
For membership, impose the prescribed equality in the original coordinates on all points of~$F$ in Proposition~\ref{tree}. A stable set on the required hyperplane supplies witnesses, and a Hausdorff limit of sets on the hyperplane stays on it. The target tests still range over the full imputation set.

For hardness use the superadditive game~$v$ constructed above on the original pairs, without null players. Write~$M$ for its player set and~$V=v(M)$. Add one player~$0$ and define, for~$S\subseteq M$,
\begin{equation*}
 w(S)=v(S),\qquad w(\{0\}\cup S)=V-v(M\setminus S)\,.
\end{equation*}
This is zero-normalized and constant-sum. For~$T\subseteq M\setminus S$, superadditivity for the disjoint coalitions~$\{0\}\cup S$ and~$T$ follows from
\begin{equation*}
 v(M\setminus S)\ge v(T)+v\bigl(M\setminus(S\cup T)\bigr)\,.
\end{equation*}
The other comparisons follow directly from superadditivity of~$v$. Since~$w(M)=V$, Lemma~\ref{restrict} identifies stable sets satisfying~$x_0=0$ with stable sets of~$v$.

To exhibit an unrestricted solution, use the two core corners of Theorem~\ref{real}, preserved by Lemma~\ref{closure}. Let~$L$ be the players receiving positive payments at the~$+$ corner and~$U_0=M\setminus L$ those paid at the~$-$ corner. Each pair contributes one member to each side. For~$i\in L$ let~$b_i$ be the budget of its pair, and set~$b(T)=\sum_{i\in T}b_i$. In particular~$b(L)=V$. For~$T\subseteq L$ the two corners give
\begin{equation*}
 v(T)=0,\qquad v(U_0\cup T)=b(T)\,.
\end{equation*}
For the second identity, complete pairs in~$U_0\cup T$ give the lower bound by superadditivity and the~$+$ corner gives the upper bound. Thus~$K=\{0\}\cup L$ has full worth, and the restricted table satisfies
\begin{equation*}
 w(T)=0,\qquad w(\{0\}\cup T)=V-b(L\setminus T)=b(T)
 \qquad(T\subseteq L)\,.
\end{equation*}

In this restriction take all imputations~$x$ with~$x_i\le b_i$ for every~$i\in L$. They belong to the restricted core because~$x(\{0\}\cup T)=V-x(L\setminus T)\ge b(T)$. For any outside imputation~$y$ at least one player in~$L$ is overpaid. Put~$J=\{i\in L:y_i<b_i\}$. Efficiency gives
\begin{equation*}
 b(J)-y(J)=y_0+\sum_{i\in L:\,y_i>b_i}(y_i-b_i)>y_0\,.
\end{equation*}
Hence~$J$ is nonempty. Set~$x_i=b_i$ on~$L\setminus J$ and~$x_i=y_i+\varepsilon$ on~$J$. For sufficiently small~$\varepsilon>0$ the upper bounds hold and~$x_0=b(J)-x(J)>y_0$. This imputation dominates~$y$ via~$\{0\}\cup J$. We have a stable set on~$K$, which extends by Lemma~\ref{restrict}.
\end{proof}

The two faces in this proof serve different purposes. The face~$x_0=0$ encodes the original decision problem. The face~$x(U_0)=0$ always carries an explicit stable set. Theorem~\ref{csconstraint} does not decide existence for arbitrary constant-sum games without a payment constraint.

\section{A sharp bound for a class of block constructions}\label{counts}

The fixed program gives no small numerical bound on the number of players. We now ask how few players can suffice when the coalitions witnessing the remaining dominance relations have a prescribed form.

Suppose the players of a zero-normalized game are partitioned into blocks~$P$ with worths~$m_P>0$ summing to the grand worth. Assume that the core projects onto the entire nonnegative budget simplex of each block. Any imputation outside the product of these simplices underpays some block, so a core point can strictly improve all its members by dividing the shortfall among them. Thus every point of~$Y=I\setminus(\C\cup\Dom(\C))$ pays each block its budget.

Discard the isolated vertices of the relation on~$Y$. Partition the remaining vertices into labels~$1,\ldots,k$. For each label~$i$ choose a distinct block~$P_i=A_i\sqcup B_i$ with both parts nonempty. Suppose there is a fixed nonempty coalition~$H$, disjoint from all the~$P_i$, such that every edge from a vertex of label~$j$ to one of label~$i$ can be witnessed by
\begin{equation}\label{label}
 A_i\cup B_j\cup H\,.
\end{equation}

\begin{prop}\label{ten}
Within this class, the least number of players in a game without a stable set is ten.
\end{prop}
\begin{proof}
\emph{The lower bound.}
No edge can join two vertices of the same label, since it would strictly improve an entire block. With at most two labels the relation is bipartite and has a stable set. Indeed, on side~$i$ let~$F_i(S)$ consist of the points that a subset~$S$ of the opposite side does not dominate. The two maps reverse inclusions, so~$F_1 F_2$ has a fixed point~$S_1$ on the first power set by the Knaster--Tarski theorem~\cite{Tarski}. Taking~$S_2=F_2(S_1)$ gives a stable set~$S_1\cup S_2$.

If~$H$ contains an entire block, no edge is possible. Suppose it is contained in a single block as a proper subset. By full projection choose~$z\in\C$ with~$z(H)=0$. At a vertex~$x$ of label~$i$ put~$\phi(x)=x(B_i)-z(B_i)$. If~$y$ of label~$j$ dominates~$x$ via~\eqref{label}, affordability and the core inequality at~$z$ give
\begin{align*}
 y(B_j)+y(H)
 &\le z(B_j)+z(A_i)-y(A_i)\\
 &< z(B_j)+z(A_i)-x(A_i)=z(B_j)+\phi(x)\,.
\end{align*}
Consequently~$\phi(y)<\phi(x)-y(H)$ and~$y(H)>x(H)$. Along a chain of successive attackers starting at~$x$ with~$x(H)>0$, the bounded function~$\phi$ decreases at each step by more than~$x(H)$. Such chains have bounded length for each fixed starting point. By induction on the maximum length, select a vertex precisely when none of its attackers is selected. Finally apply the same rule to vertices with~$x(H)=0$, whose attackers all have positive payment on~$H$. This gives a stable set.

In each case the isolated vertices and the core can be adjoined. Nonexistence therefore requires at least three label blocks and at least two more blocks met partially by~$H$. Each of these five blocks has at least two players.

\medskip
\noindent\emph{A ten-player game.}
We use a variant of the game in~\cite[Section~3]{Lucas}. Take five pairs of worth~$1$ and grand worth~$5$. On the product of the pair simplices write the first three splits as~$(a_i,b_i)=(1-t_i,t_i)$ for~$1\le i\le3$, and the last two as~$(p,1-p)$ and~$(q,1-q)$. A payment symbol also names its player. For each~$J\subseteq\{1,2,3\}$ with~$|J|\ge2$ and each nonempty~$C\subseteq\{p,q\}$ give the guard coalition
\begin{equation*}
 \{a_i:i\in J\}\cup C
 \qquad\text{worth}\qquad |J|+|C|-1\,.
\end{equation*}
For each arrow~$j\to i$ in the cycle~$1\to2\to3\to1$, give~$\{a_i,b_j,p,q\}$ worth~$2$. All other proper coalitions have worth zero.

In the paired box the core is given by
\begin{equation}\label{ten-core}
 t_1+t_2+t_3+(1-p)+(1-q)\le1\,.
\end{equation}
The guard with all three labels and both clocks requires this inequality. It implies every other guard inequality by nonnegativity of the summands. It also implies~$1-t_i+t_j+p+q\ge2+2t_j$ for every cyclic coalition. Every pair has full projection, since any one of the five summands in~\eqref{ten-core} may range over~$[0,1]$ with the others zero.

A guard can dominate a box point from within the box only if every payment in that guard is below~$1$ at the target and the deficits from~$1$ sum to more than~$1$. Conversely, under those conditions divide the included deficits by their sum and set the other deficits in~\eqref{ten-core} to zero. This gives a core dominator through the guard. A core point cannot dominate a box point through a cyclic coalition, since affordability there would force~$t_j=0$, precluding a strict gain for~$b_j$.

Consider a cyclic edge in~$Y$ from a source with parameters~$(t_1,t_2,t_3,p,q)$ to a target with primed parameters. Set~$\Delta=2-p-q$. Strict gains and affordability give
\begin{equation*}
 t_j>t'_j\ge0,\qquad t_i<t'_i,\qquad p>p',\quad q>q',
 \qquad t_i+\Delta\ge 1+t_j\,.
\end{equation*}
If~$t_i>0$, at least one clock is below~$1$, since~$t_i\le1$. Use the guard with labels~$i,j$ and exactly the clocks below~$1$. Its deficits at the source are positive and sum to~$t_i+t_j+\Delta\ge1+2t_j>1$. The source would be core-dominated. Thus~$t_i=0$ and~$p+q\le1-t_j<1$. A second positive label at the source would now give core domination using both clocks. The target has~$t'_i>0$ and~$p'+q'<1$, so it too has exactly one positive label.

Conversely, all points with just one positive~$t_i$ and~$p+q<1$ belong to~$Y$. They violate~\eqref{ten-core}, each guard contains a player paid~$1$, and no core point can attack them through a cyclic coalition. Label these points by the index of the positive coordinate. Between the resulting three sets the edges are precisely those in cyclic order with both clocks strictly increasing from target to source and~$t_j+p+q\le1$ at the source. All other residual points are isolated. The witnesses have form~\eqref{label} with~$A_i=\{a_i\}$, $B_i=\{b_i\}$ and~$H=\{p,q\}$.

At fixed clocks the incoming edges are independent of the positive label payment. At any clock sum below~$1$ a sufficiently small positive payment is affordable. Hence Lemma~\ref{persist} applies with two clocks, bound~$1$ and payment interval~$(0,1]$. Lemma~\ref{cycle} now gives a contradiction for the triangle of labels, which has no outside attacker. This proves sharpness.
\end{proof}

The ten-player bound uses the specific witnesses~\eqref{label}. It gives no new lower bound for arbitrary games. In a constant-sum game the core inequalities for complementary coalitions force equality on every coalition. In the zero normalization, equality on singletons would force the grand worth to be zero. A zero-normalized constant-sum game with positive grand worth therefore has empty core, so the construction in Theorem~\ref{real} cannot apply directly.

\printbibliography
\end{document}